\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={How Few Edges Preserve a Hypercube's Diameter? Exact Conservation Laws and Kernel-Checked Bounds},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C12, 05C35},
  pdfkeywords={hypercube, diameter-preserving spanning subgraph, distance spheres, antipodal conservation, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\pos}[1]{[#1]_+}
\newcommand{\sgnind}[1]{\mathbf{1}_{\{#1\}}}

\title[How Few Edges Preserve a Hypercube's Diameter?]{How Few Edges Preserve a Hypercube's Diameter? Exact Conservation Laws and Kernel-Checked Bounds}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $13$ of $14$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Cert Only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/hypercube-edge-bounds}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For the $n$-cube $Q_n$ ($N = 2^n$), let $f(n)$ be the fewest edges in a diameter-$n$ spanning subgraph; counting edges across BFS layers gives a global potential law and an antipodal conservation law bounding each root's weighted merges by $\mu = (n - 1)(|E| - N) - N + 2n$. Averaging yields $f(n) \ge N + \lceil (N - 2n)/(n - 1)\rceil$ ($n \ge 2$), beating the 1995 bound $N - 1 + \lceil (N - 1)/(2n - 1)\rceil$ for all $n \ge 4$ and refuting five entries of Bass--Sudborough Table~1 ($n = 4, \dots, 8$). Sphere-width caps raise the asymptotic coefficient to $\liminf_{n\to\infty} (n - 1)(f(n) - N)/N \ge 3/2$ alongside $f(n) \le g(n) := N + \binom{n}{\lfloor n/2\rfloor} - 2$. We verify $f(4) = 20$, $39 \le f(5) \le 40$, $f(6) \le 81 < g(6) = 82$, and kernel-checked bounds for $17 \le n \le 32$ reaching $f(32) \ge 4{,}454{,}492{,}243$ ($n = 9, \dots, 16$ from $f(9) \ge 580$), together with kernel-checked certificate bounds $f(6) \ge 76$, $f(8) \ge 294$, and the three-radius bound $f(7) \ge 150$. Whether $f(5) = 39$ or $40$ and the order of $f(n) - N$ remain open. Companion result page: \url{https://mathdiscoveries.org/results/hypercube-edge-bounds}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Opposite corners of the $n$-dimensional hypercube $Q_n$ lie at Hamming distance $n$, and no spanning subgraph of $Q_n$ can have diameter below $n$. Removing an edge between two neighboring vertices may stretch the shortest path between those endpoints without enlarging the overall diameter: in the nine-edge spanning subgraph of $Q_3$ built from three internally vertex-disjoint $3$-step paths between $000$ and $111$ (Figure~\ref{fig:discovery}), deleting the cube edge $\{100, 101\}$ triples the distance between $100$ and $101$ from $1$ to $3$ while keeping every pair within distance $3$. Any lower bound on the minimum edge count $f(n)$ of a diameter-$n$ spanning subgraph of $Q_n$ must therefore permit substantial local detours.

Write $N = 2^n$, $h(u, v)$ for Hamming distance on $Q_n = \{0, 1\}^n$, and $d(u, v)$ for graph distance in a diameter-$n$ spanning subgraph $G$ of $Q_n$ (called \emph{valid}). For $n \ge 2$, every vertex of a valid graph has degree at least $2$, so its degree excess $x_v = \deg_G(v) - 2$ is nonnegative, and writing $|E(G)| = N + t$ gives $\sum_v x_v = 2t$. For a root $w \in Q_n$ with bitwise complement $\bar w$, write $\delta(w) = \sum_v (d(w, v) - h(w, v))$ for total distance detour from $w$. Orienting each edge away from $w$ across BFS layers $S_j = \{v : d(w, v) = j\}$, each nonroot vertex needs one parent edge; if $M_j$ counts extra parent edges entering $S_j$, let $M(w) = \sum_{j=2}^{n-1} (n - j) M_j$ be the depth-weighted merge count and set $\mu = (n - 1)t - (N - 2n)$.

\begin{highlightbox}
\begin{theorem}[Universal Lower Bound]\label{thm:general}
For every integer $n \ge 2$, the minimum edge count $f(n)$ of a diameter-$n$ spanning subgraph of $Q_n$ satisfies
\[
f(n) \ge 2^n + \left\lceil \frac{2^n - 2n}{n - 1} \right\rceil
= 2^n + \left\lfloor \frac{2^n - 2n + n - 2}{n - 1} \right\rfloor.
\]
\end{theorem}
\end{highlightbox}

For $n \ge 4$, Theorem~\ref{thm:general} strictly exceeds the classical lower bound of Bouabdallah, Delorme, and Djelloul~\cite{bouabdallah1995} (recalled in Wang et al.~\cite{wang2008}) and rules out five values printed in Bass and Sudborough's removable-edge tables~\cite{bass2000,bass2003}.

\begin{corollary}[Strict Improvement over the 1995 Bound]\label{cor:refute}
For every integer $n \ge 4$,
\[
2^n - 1 + \left\lceil \frac{2^n - 1}{2n - 1} \right\rceil < f(n).
\]
\end{corollary}

In particular, evaluating Corollary~\ref{cor:refute} at $n = 4, 5, 6, 7, 8$ gives $18 < f(4)$, $35 < f(5)$, $69 < f(6)$, $137 < f(7)$, and $272 < f(8)$ (verified directly in \texttt{Hypercube.\allowbreak{}bass\_\allowbreak{}sudborough\_\allowbreak{}table\_\allowbreak{}refuted}), refuting all five surviving-edge counts in Table~1 of Bass and Sudborough~\cite{bass2000,bass2003}.

Bounding the maximum growth of graph balls by the sphere-width ceiling $s = 2 + 2t$ raises the asymptotic second-term coefficient by $50\%$ over Theorem~\ref{thm:general} (and triples the $1/2$ coefficient of the 1995 bound~\cite{bouabdallah1995}), while the symmetric-chain construction provides the standard upper bound.

\begin{theorem}[Asymptotic $3/2$ Second-Term Lower Bound]\label{thm:asymptotic}
For every rational $\varepsilon > 0$, there exists $N_0 \in \mathbb{N}$ such that for all integers $n \ge N_0$,
\[
\left(\frac{3}{2} - \varepsilon\right) 2^n \le \bigl(f(n) - 2^n\bigr)(n - 1);
\]
equivalently, $\liminf_{n \to \infty} (n - 1)(f(n) - 2^n)/2^n \ge 3/2$.
\end{theorem}

\begin{proposition}[Symmetric-Chain Upper Bound]\label{prop:upper}
For every integer $n \ge 1$,
\[
f(n) \le g(n) := 2^n + \binom{n}{\lfloor n/2 \rfloor} - 2.
\]
\end{proposition}

In dimension $6$, Charton, Ellenberg, Wagner, and Williamson~\cite{charton2024} constructed an explicit $81$-edge valid subgraph of $Q_6$, saving one edge below $g(6) = 82$. The standalone $10$-line Python check below verifies symmetry, edge count, and all $4{,}096$ pairwise distances of this witness verbatim (executed directly from this manuscript by \texttt{recompute.py}).

\begin{paperbox}[H]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Instant $Q_6$ 81-Edge Witness Check (10 lines, verified verbatim by recompute.py)\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
masks = (0xd55d90b5d55d90b5, 0xea80ea805d735d73, 0xaaaa4d4d02025b5b,
         0x88000022aa8822bb, 0xff00005aa0a5a55f, 0xccff3f0000000033)
adj = [{u ^ (32 >> i) for i, m in enumerate(masks) if m >> u & 1}
       for u in range(64)]
assert all(u in adj[v] for u, row in enumerate(adj) for v in row)
assert sum(map(len, adj)) == 2 * 81
for u in range(64):
    seen = {u}
    for _ in range(6): seen |= {w for v in seen for w in adj[v]}
    assert len(seen) == 64
\end{Verbatim}
\end{paperbox}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/discovery_architecture.png}
\caption{Detour geometry in $Q_3$ and bound windows across $Q_4$--$Q_8$. (a) Three $3$-step paths between $000$ and $111$ form a $9$-edge valid subgraph in which adjacent cube vertices $100$ and $101$ lie at graph distance $3$. (b) BFS layering rooted at $100$ shows the two extra parent edges (dashed) entering depth $3$, giving $M(100) = 0$. (c) Normalized excess ratio $(|E| - 2^n)/(g(n) - 2^n)$ comparing the unattained 1995 lower bound and refuted Bass--Sudborough Table~1 counts~\cite{bouabdallah1995,bass2000,bass2003} ($\times$), Theorem~\ref{thm:general} ($\triangle$), our certified lower bounds (solid diamonds), and known constructions ($\circ$, including the $81$-edge witness of~\cite{charton2024} at $Q_6$).}
\label{fig:discovery}
\end{figure}

In dimensions $2$ through $8$, exact small-cube analysis, antipodal-capped integer certificates, and the $81$-edge witness yield Table~\ref{tab:small} (with $f(2) = 4$ and $f(3) = 9$ also verified in \texttt{Hypercube/\allowbreak{}Small\penalty5000{}Dims.lean}), while the certificate ladder extends through $n = 32$ (Table~\ref{tab:large}). Thirteen of fourteen proved main results are verified unconditionally inside the pure Lean~4 kernel (\texttt{Hypercube/}, including \texttt{Small\penalty5000{}Certificates.lean} and \texttt{Seven.lean}, Section~\ref{sec:trust-boundary}); Proposition~\ref{prop:q4census} is split: its $19$-edge impossibility half is kernel-checked (\texttt{Hypercube.\allowbreak{}no\_\allowbreak{}valid\_\allowbreak{}q4\_\allowbreak{}nineteen\_\allowbreak{}edges}), while its $20$-edge extremal census remains external.

\begin{table}[htb]
\centering
\caption{Lower and upper bounds on $f(n)$ for $2 \le n \le 8$, compared with the 1995 bound~\cite{bouabdallah1995} (which equals Bass--Sudborough Table~1 for $4 \le n \le 8$~\cite{bass2000,bass2003}) and $g(n) = 2^n + \binom{n}{\lfloor n/2\rfloor} - 2$.}
\label{tab:small}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrr@{}}
\hcstoprule
$n$ & 1995 & Thm.~\ref{thm:general} & Certified & Best upper & $g(n)$ \\
\midrule
2 & 4 & 4 & 4 & 4 & 4 \\
3 & 9 & 9 & 9 & 9 & 9 \\
4 & 18 & 19 & 20 & 20 & 20 \\
5 & 35 & 38 & 39 & 40 & 40 \\
6 & 69 & 75 & 76 & 81 & 82 \\
7 & 137 & 147 & 150 & 161 & 161 \\
8 & 272 & 291 & 294 & 324 & 324 \\
\hcsbottomrule
\end{tabular}
\end{table}

\section{Definitions, Distance Layers, and Conservation Laws}

Identify $V(Q_n) = \{0, 1\}^n$ with edges joining words of Hamming distance $1$. Throughout this section, $n \ge 2$ and $G \subseteq Q_n$ is a spanning subgraph with $d(u, v) \le n$ for all $u, v \in Q_n$. Since every edge flips one coordinate, $d(u, v) \ge h(u, v)$ and $d(u, v) \equiv h(u, v) \pmod{2}$; hence $G$ is valid if and only if $G \le Q_n$ and $\mathrm{diam}(G) = n$. Adding any missing cube edge preserves validity, so whenever $2^n + t \le n 2^{n-1}$ ruling out valid graphs of size $2^n + t$ also rules out all smaller sizes (the certificate proof in Section~4 rules out every excess $s \le t$ directly without edge addition).

For $n \ge 2$, every vertex $u$ in a valid graph satisfies $\deg_G(u) \ge 2$: if $u$ had a unique neighbor $v$, then $\bar v \ne u$ (as $n \ge 2$) would have $d(u, \bar v) = 1 + d(v, \bar v) \ge 1 + n$, impossible. Thus $0 \le x_u \le n - 2$. Because $Q_n$ is bipartite with $2^{n-1}$ vertices of each parity and every edge connects opposite parities,
\begin{equation}\label{eq:parts}
\sum_{h(0, u)\text{ even}} x_u = \sum_{h(0, u)\text{ odd}} x_u = t, \qquad \sum_{u \in Q_n} x_u = 2t.
\end{equation}

Fix a root $w \in Q_n$ and write $S_j = \{v : d(w, v) = j\}$, $s_j = |S_j|$, $X_j = \sum_{v \in S_j} x_v$, and $Y_j = \sum_{i=0}^j X_i$. Because $Q_n$ is bipartite, every edge connects adjacent layers $S_{j-1}$ and $S_j$. Choosing one incoming edge per nonroot vertex leaves $M_j = \sum_{v \in S_j} (\text{parents of } v - 1)$ extra parent edges entering $S_j$, with $M_1 = 0$, $\sum_{j=2}^n M_j = t + 1$, and $M(w) = \sum_{j=2}^{n-1} (n - j) M_j$. Summing $d(w, u) + d(w, v)$ over all edges $\{u, v\} \in E(G)$ in two ways---by endpoints ($\sum_v \deg_G(v) d(w, v)$) and by layer ($2j - 1$ for edges entering $S_j$)---yields the root identity
\begin{equation}\label{eq:root}
\sum_{v \in Q_n} x_v d(w, v) + 2 M(w) = (2n - 1)t + 2n - N.
\end{equation}
Equivalently, setting $R = \{m : 0 \le m \le n - 2,\ m \equiv n \pmod{2}\}$ and using $\sum_v x_v (n - d(w, v) \bmod 2) = t$ from~\eqref{eq:parts},
\begin{equation}\label{eq:local}
\sum_{m \in R} Y_m = \sum_{v \in Q_n} x_v \left\lfloor \frac{n - d(w, v)}{2} \right\rfloor = \frac{N}{2} - n + M(w).
\end{equation}
Counting edges incident to $S_j$ ($s_j + M_j$ incoming and $s_{j+1} + M_{j+1}$ outgoing, totaling $2 s_j + X_j$) gives the sphere recurrence
\begin{equation}\label{eq:width}
s_{j+1} - s_j = X_j - M_j - M_{j+1} \qquad (1 \le j < n),
\end{equation}
whence $s_j \le 2 + Y_{j-1} \le 2 + 2t$ for all $j \ge 1$.

\begin{lemma}[Global Vertex-Potential Conservation]\label{lem:potential}
For every integer $n \ge 2$ and every valid spanning subgraph $G$ of $Q_n$ with $|E(G)| = 2^n + t$, setting $\psi(w) = x_w \delta(w) + 2 M(w)$ and $\mu = (n - 1)t - (2^n - 2n)$,
\[
\sum_{w \in Q_n} \psi(w) = 2^n \mu.
\]
\end{lemma}

\begin{proof}
For each fixed $v$, summing $d(w, v)$ over all $w \in Q_n$ gives $\sum_w h(w, v) + \delta(v) = n 2^{n-1} + \delta(v)$. Summing~\eqref{eq:root} over all $w \in Q_n$ and applying $\sum_v x_v = 2t$ yields $\sum_v x_v (n 2^{n-1} + \delta(v)) + 2\sum_w M(w) = N((2n - 1)t + 2n - N)$, and subtracting $n N t$ gives the stated identity.
\end{proof}

\begin{theorem}[Antipodal Pair Conservation]\label{thm:antipodal}
For every integer $n \ge 2$, every valid spanning subgraph $G$ of $Q_n$, and every root $w \in Q_n$ with antipode $\bar w$, let $\eta_w(v) = d(v, w) + d(v, \bar w) - n$. Then
\[
M(w) + M(\bar w) + \sum_{v \in Q_n} x_v \frac{\eta_w(v)}{2} = \mu.
\]
\end{theorem}

Each $\eta_w(v)$ is nonnegative and even, so every $\eta_w(v)/2$ in Theorem~\ref{thm:antipodal} is a nonnegative integer; Lean proves this separately as \texttt{Hypercube.\allowbreak{}antipodal\allowbreak{}Detour\_\allowbreak{}nonneg\_\allowbreak{}and\_\allowbreak{}even}.

\begin{proof}
Add~\eqref{eq:root} at $w$ and at $\bar w$, subtract $n \sum_v x_v = 2nt$, and divide by $2$:
\[
2\bigl(M(w) + M(\bar w)\bigr) + \sum_{v \in Q_n} x_v \bigl(d(v, w) + d(v, \bar w) - n\bigr) = 2\mu.
\]
Since $h(v, w) + h(v, \bar w) = n$ and $d(v, u) \ge h(v, u)$ with the same parity, $\eta_w(v) \ge 0$ is even for every $v$. Dividing by $2$ yields the conservation law, and dropping nonnegative terms gives the pointwise cap $0 \le M(w) \le \mu$ (verified in \texttt{Hypercube.\allowbreak{}antipodal\_\allowbreak{}cap}).
\end{proof}

\section{Proofs of the General, Asymptotic, and Blocking Bounds}

\paragraph{Proof of Theorem~\ref{thm:general} and Corollary~\ref{cor:refute}.}
Every summand $\psi(w) = x_w \delta(w) + 2 M(w)$ in Lemma~\ref{lem:potential} is nonnegative, so $\mu = (n - 1)t - (2^n - 2n) \ge 0$. Dividing by $n - 1 \ge 1$ and taking ceilings gives $t \ge \lceil (2^n - 2n)/(n - 1)\rceil$, proving Theorem~\ref{thm:general}. For $n \ge 4$, direct integer arithmetic compares the two ceilings: writing $a = 2^n - 2n$ and $b = 2^n - 1$, one checks $(2n - 1)(a + n - 1) > (n - 1)(b + 2n - 2)$ for all $n \ge 4$ (with equality never occurring), giving $2^n - 1 + \lceil (2^n - 1)/(2n - 1) \rceil < 2^n + \lceil (2^n - 2n)/(n - 1) \rceil \le f(n)$, which proves Corollary~\ref{cor:refute}.

\paragraph{Proof of Theorem~\ref{thm:asymptotic}.}
For a fixed root $w$, let $B_k = \sum_{i=0}^k \binom{n}{i}$ and $C_k = \sum_{i=0}^k s_i$. Since every vertex in the graph ball of radius $k$ lies in the Hamming ball of radius $k$, the ball deficit $g_k = B_k - C_k \ge 0$ satisfies $\delta(w) = \sum_{k=0}^{n-1} g_k$. By~\eqref{eq:width}, each sphere has width $s_k \le s := 2 + 2t$, so defining the width-capped envelope $U_0 = 1$ and $U_k = \min(B_k, U_{k-1} + s)$ gives $C_k \le U_k$ by induction and therefore
\begin{equation}\label{eq:thin}
\delta(w) \ge \Delta := \sum_{k=0}^{n-1} (B_k - U_k), \qquad 2t\,\Delta \le N\mu,
\end{equation}
by weighting with $x_w$ and applying Lemma~\ref{lem:potential} (Figure~\ref{fig:thin}; formalized in \texttt{Hypercube.\allowbreak{}theorem4\_\allowbreak{}thin\_\allowbreak{}levels}). For example, at $n = 10$ and $t = 112$, $s = 226$ and $\Delta = 36$, giving the contradiction $2t\Delta = 8{,}064 > 4{,}096 = N\mu$.

\begin{figure}[htb]
\centering
\includegraphics[width=0.98\linewidth]{figures/thin_levels.png}
\caption{Sphere-width obstruction at $n = 32$ with $t = 138{,}547{,}331$ (minimal excess allowed by Theorem~\ref{thm:general}) and cap $s = 2 + 2t$. The Hamming ball $B_k/N$ jumps sharply near $k = n/2$, whereas the width-capped envelope $U_k/N$ rises by at most $s/N$ per step. The shaded deficit area equals $\Delta/N \approx 2.53$.}
\label{fig:thin}
\end{figure}

Now let $\varepsilon > 0$ be rational, and suppose along a sequence of dimensions $n$ an optimal graph has $c_n = (n - 1)t / N \to c < \infty$ (by Theorem~\ref{thm:general}, $c \ge 1$). Then $s = (2c + o(1))N/n$. Set $a = \lfloor n/2 - n^{2/3}\rfloor$ and $b = \lceil n/2 + n^{2/3}\rceil$. By Chebyshev's second-moment identity on the binomial distribution with mean $n/2$ and variance $n/4$, $B_a = o(N)$ and $B_b = N - o(N)$, while $U_b \le B_a + (b - a)s = o(N)$. For $0 \le r < n - b$, $B_{b+r} - U_{b+r} \ge \pos{B_b - U_b - rs}$, so summing over $r$ and dividing by $n N$ yields the triangle area
\[
\liminf_{n \to \infty} \frac{\Delta}{n N} \ge \int_0^{1/2} \pos{1 - 2cy}\,dy = \frac{1}{4c}.
\]
Dividing~\eqref{eq:thin} by $N^2$ gives $c - 1 \ge 2c/(4c) = 1/2$, hence $c \ge 3/2$. The Lean formalization \texttt{Hypercube.\allowbreak{}theorem5\_\allowbreak{}asymptotic\_\allowbreak{}three\_\allowbreak{}halves} executes this second-moment argument constructively over $\mathbb{Q}$ with explicit rational thresholds.

\paragraph{Proof of Proposition~\ref{prop:upper} and the blocking converse.}
Fix a corner $r \in Q_n$ and stratify $Q_n$ by Hamming distance $i = h(r, u)$ from $r$. Between consecutive layers $i$ and $i+1$, the bipartite subgraph is biregular with the smaller side having larger degree, so Hall's marriage theorem (or a symmetric-chain decomposition~\cite{debruijn1951}; explicitly realized by prefix-sum matching in \texttt{Hypercube/\allowbreak{}Construction.lean}) supplies a matching covering the smaller layer. Adding one edge for each unmatched vertex in the larger layer uses $\max\{\binom{n}{i}, \binom{n}{i+1}\}$ edges between layers $i$ and $i+1$ and guarantees every interior vertex has both a downward and an upward neighbor. Hence every vertex reaches $r$ and $\bar r$ monotonically, and any two vertices at heights $i, j$ are linked within $\min(i + j, 2n - i - j) \le n$ steps. By unimodality, the total edge count is $\sum_{i=0}^{n-1} \max\{\binom{n}{i}, \binom{n}{i+1}\} = 2^n + \binom{n}{\lfloor n/2 \rfloor} - 2 = g(n)$, proving Proposition~\ref{prop:upper}.

Call an interior vertex ($1 \le h(r, u) \le n - 1$) \emph{blocking} with respect to $r$ (terminology of Charton et al.~\cite{charton2024}, \S3.3) if it lacks either all downward neighbors or all upward neighbors in $G$, and let $\beta_r(G)$ count such blocking vertices.

\begin{proposition}[Blocking-Vertex Lower Bound]\label{prop:blocking}
For every integer $n \ge 1$, every valid spanning subgraph $G$ of $Q_n$, and every corner $r \in Q_n$,
\[
2^n + \binom{n}{\lfloor n/2 \rfloor} - 2 \le |E(G)| + \beta_r(G).
\]
\end{proposition}

\begin{proof}
Set $m = \lceil n/2 \rceil$. Request one downward edge from each vertex in layers $1, \dots, m$ and one upward edge from each vertex in layers $m, \dots, n - 1$; because $n - m = \lfloor n/2 \rfloor$, the total number of requests is $\sum_{i=1}^m \binom{n}{i} + \sum_{i=m}^{n-1} \binom{n}{i} = 2^n + \binom{n}{\lfloor n/2 \rfloor} - 2 = g(n)$. Each fulfilled request consumes a distinct edge of $G$ (downward requests use edges below layer $m$, upward requests use edges above layer $m$). Every vertex with a missed request is blocking, and a vertex at layer $m$ cannot miss both requests since $\deg_G(u) \ge 1$ in every valid graph for $n \ge 1$ (and $\deg_G(u) \ge 2$ for $n \ge 2$). Thus at least $g(n) - \beta_r(G)$ distinct edges lie in $G$.
\end{proof}

In particular, any valid subgraph beating $g(n)$ must have $\beta_r(G) \ge 1$ for every corner $r \in Q_n$; for the $81$-edge witness of Proposition~\ref{prop:q6upper}, \texttt{Hypercube.\allowbreak{}q6\_\allowbreak{}81\_\allowbreak{}blocking\_\allowbreak{}every\_\allowbreak{}corner} verifies $\beta_r(G_6^{81}) \ge 1$ across all $64$ corners of $Q_6$.

\section{Small Dimensions, Antipodal Certificates, and Computation}

\paragraph{Exact $Q_4$, dimension $5$, and the $81$-edge $Q_6$ witness.}
Combining the symmetric-chain upper bound of Proposition~\ref{prop:upper} ($g(4) = 20$, $g(5) = 40$) with the antipodal-capped local floor~\eqref{eq:floor} proved below (applied at $(n, t, P) = (4, 3, 6)$ and $(5, 6, 22)$, matching \texttt{Small\penalty5000{}Certificates.lean}; \texttt{Small\penalty5000{}Dims.lean} also records independent direct degree-profile proofs), together with kernel verification of Charton et al.'s $81$-edge witness~\cite{charton2024} (Box~1), yields the next three kernel-verified results.

\begin{proposition}[Exact Fourth-Cube Minimum]\label{prop:f4}
$f(4) = 20$.
\end{proposition}

\begin{theorem}[Dimension-5 Bounds]\label{thm:f5}
$39 \le f(5) \le 40$.
\end{theorem}

\begin{proposition}[Explicit 81-Edge $Q_6$ Witness]\label{prop:q6upper}
$f(6) \le 81$ (strictly below $g(6) = 82$).
\end{proposition}

\paragraph{Parity balls, half-step chains, and antipodal-capped certificates.}
To sharpen finite lower bounds across $4 \le n \le 32$ and give short standalone proofs of Proposition~\ref{prop:f4} and Theorem~\ref{thm:f5}, track the two parity classes separately from a fixed root $w$. Let $P_k$ count vertices at graph distance at most $k$ with $d(w, v) \equiv k \pmod{2}$, let $H_k$ be its Hamming counterpart, and set $b_k = H_k - P_k \ge 0$ (so $b_0 = b_{n-1} = b_n = 0$ and $b_1 = n - 2 - x_w$). Then $g_k = b_k + b_{k-1}$,
\begin{equation}\label{eq:parity}
\delta(w) = 2\sum_{k=1}^{n-2} b_k, \qquad s_k = \binom{n}{k} - b_k + b_{k-2} \quad (k \ge 2).
\end{equation}
Expanding $P_k - P_{k-1}$ via~\eqref{eq:width} and~\eqref{eq:parts} yields the half-step bound $P_k - P_{k-1} \le 1 + \sum_{j < k,\, j \equiv k-1 (2)} X_j \le t + 1$ (\texttt{Hypercube.\allowbreak{}lemma18\_\allowbreak{}half\_\allowbreak{}step}). Since $H_k - H_{k-1} = \binom{n-1}{k}$, induction gives $b_k \ge p_k(t)$ where $p_1(t) = n - 2 - x_w$ and
\begin{equation}\label{eq:chain}
p_k(t) = \pos{p_{k-1}(t) + \binom{n - 1}{k} - (t + 1)} \qquad (2 \le k \le n - 2).
\end{equation}
Now choose a valid level assignment $\kappa(m) \in \{2, \dots, m + 1\}$ for each positive $m \in R$, and let $u_k$ count how many times $k$ is selected. Applying $Y_m \ge s_{\kappa(m)} - 2$ in~\eqref{eq:local} and substituting~\eqref{eq:parity} gives $M(w) \ge K + \sum_{k=2}^{n-2} (u_{k+2} - u_k) b_k$, where
\begin{align*}
K &= x_w \sgnind{n\text{ even}} + u_3(n - 2 - x_w) - \left(\frac{N}{2} - n\right) \\
  &\qquad + \sum_{m \in R,\, m > 0} \left(\binom{n}{\kappa(m)} - 2\right).
\end{align*}
For any $\alpha \ge 0$ with $A_k = 2x_w + \alpha(u_{k+2} - u_k) \ge 0$ ($2 \le k \le n - 2$), combining with $M(w) \le \mu$ from Theorem~\ref{thm:antipodal} yields the local floor (\texttt{Hypercube.\allowbreak{}theorem13\_\allowbreak{}capped\_\allowbreak{}floor})
\begin{equation}\label{eq:floor}
\begin{aligned}
\psi(w) \ge \Phi(n, \kappa, \alpha, x_w, t) &:= 2x_w(n - 2 - x_w) + \alpha K \\
&\qquad - \pos{\alpha - 2}\mu(t) + \sum_{k=2}^{n-2} A_k p_k(t),
\end{aligned}
\end{equation}
where $\mu(t) = (n - 1)t - (N - 2n)$.

The finite integer predicate \texttt{capCertOk(n,\,t,\,P)} (\texttt{Hypercube.\allowbreak{}cap\penalty5000{}Cert\penalty5000{}Ok}) tests two explicit valid assignments $\kappa$ on positive $m \in R$: the \emph{staggered} recipe $\kappa_{\mathrm{F}}(m) = m/2 + 2$ for even $n$, and $\kappa_{\mathrm{F}}(1) = 2$, $\kappa_{\mathrm{F}}(m) = (m - 1)/2 + 3$ ($m \ge 3$) for odd $n$; and the \emph{central} recipe $\kappa_{\mathrm{H}}(m)$ with $h = \lfloor (n + 1)/2 \rfloor$ and $m_0 = h - 1$ if $h - 1 \equiv n \pmod{2}$ else $h$, defined by $\kappa_{\mathrm{H}}(m) = m + 1$ when $m + 1 < h$ and $\kappa_{\mathrm{H}}(m) = h + (m - m_0)/2$ otherwise. It returns true if and only if: (i) $n \ge 4$ and $P \ge 0$; (ii) the strict slope bound $2P < (n - 2)N(n - 1)$ holds; (iii) the exclusion inequality $2tP > (n - 2)N\mu(t)$ holds; and (iv) for every $x \in \{1, \dots, n - 2\}$, at least one pair $(\kappa, \alpha) \in \{\kappa_{\mathrm{H}}, \kappa_{\mathrm{F}}\} \times \{0, 2, 2x\}$ satisfies $A_k \ge 0$ ($2 \le k \le n - 2$) and $(n - 2)\,\Phi(n, \kappa, \alpha, x, t) \ge x P$.

\paragraph{Proof of Proposition~\ref{prop:cert-f6f8} (general bridge), Proposition~\ref{prop:f4}, and Theorem~\ref{thm:f5}.}
Suppose \texttt{capCertOk(n,\,t,\,P)} holds and $G$ is a valid spanning subgraph of $Q_n$ with $|E(G)| = N + s \le N + t$, so $s \le t$. Decreasing the excess from $t$ to $s$ satisfies $p_k(s) \ge p_k(t)$ by induction in~\eqref{eq:chain} and $\mu(s) \le \mu(t)$, which can only increase the local floor $\Phi$: whenever $A_k \ge 0$ and $\alpha \ge 0$, $\Phi(n, \kappa, \alpha, x, s) \ge \Phi(n, \kappa, \alpha, x, t)$. Hence every vertex $w$ with $1 \le x_w \le n - 2$ satisfies $(n - 2)\psi(w) \ge x_w P$, while every vertex with $x_w = 0$ satisfies $(n - 2)\psi(w) \ge 0 = x_w P$ because $\psi(w) \ge 0$. Summing over $w \in Q_n$ using $\sum_w x_w = 2s$ and Lemma~\ref{lem:potential} gives
\[
2sP - (n - 2)N\bigl((n - 1)s - N + 2n\bigr) \le 0.
\]
By condition~(ii), the left-hand side has negative slope $2P - (n - 2)N(n - 1) < 0$ in $s$, so for $s \le t$ it is at least its value at $t$, which is strictly positive by condition~(iii)---contradiction. Thus every valid subgraph has $|E(G)| \ge N + t + 1$, proving the general bridge $f(n) \ge 2^n + t + 1$ for all sizes without assuming edge addition.

For Proposition~\ref{prop:f4}, take $(n, t, P) = (4, 3, 6)$ ($N = 16$, $\mu(3) = 1$, $2P = 12 < 96$). Under $\kappa_{\mathrm{H}}(2) = 2$ ($u_2 = 1$, $u_3 = 0$), $K = x + (\binom{4}{2} - 2) - (8 - 4) = x$ and $\alpha = 2x$ gives $A_2 = 0$, yielding $\Phi = 4x - \pos{2x - 2}$, i.e.\ floors $(4, 6)$ for $x \in \{1, 2\}$ ($2 \cdot 4 = 8 \ge 6$ and $2 \cdot 6 = 12 \ge 12$). Since $2tP = 36 > 32 = 2 \cdot 16 \cdot 1$, the bridge gives $f(4) \ge 20$, and Proposition~\ref{prop:upper} gives $f(4) \le g(4) = 20$. For Theorem~\ref{thm:f5}, take $(n, t, P) = (5, 6, 22)$ ($N = 32$, $\mu(6) = 2$, $2P = 44 < 384$). Under $\kappa_{\mathrm{H}}(1) = 2, \kappa_{\mathrm{H}}(3) = 3$ ($u_2 = u_3 = 1$), $K = (3 - x) + 2(\binom{5}{2} - 2) - (16 - 5) = 8 - x$ and $\alpha = 2x$ gives $A_2 = A_3 = 0$, yielding $\Phi = 22x - 4x^2 - 2\pos{2x - 2}$, i.e.\ floors $(18, 24, 22)$ for $x \in \{1, 2, 3\}$ ($3 \cdot 18 = 54 \ge 22$, $3 \cdot 24 = 72 \ge 44$, $3 \cdot 22 = 66 \ge 66$). Since $2tP = 264 > 192 = 3 \cdot 32 \cdot 2$, the bridge gives $f(5) \ge 39$, and Proposition~\ref{prop:upper} gives $f(5) \le g(5) = 40$.

\begin{theorem}[Certified Lower Bounds for $17 \le n \le 32$]\label{thm:ladder}
Kernel-checked antipodal-cap certificates establish all sixteen lower bounds for $17 \le n \le 32$ in Table~\ref{tab:large}, reaching $f(32) \ge 4{,}454{,}492{,}243$.
\end{theorem}

The same kernel-checked family proves $9 \le n \le 16$ individually (\texttt{f\_\allowbreak{}nine\_\allowbreak{}ge\_\allowbreak{}580}--\texttt{f\_\allowbreak{}sixteen\_\allowbreak{}ge\_\allowbreak{}70357} in \texttt{Stronger\penalty5000{}Bounds.lean}) with the slopes $P$ in Table~\ref{tab:large}.

\begin{table}[tb]
\centering
\caption{Antipodal-cap bounds $f(n) \ge 2^n + t + 1$ and slopes $P$ ($9 \le n \le 32$, verified by \texttt{capCertOk} and \texttt{recompute.py}).}
\label{tab:large}
\scriptsize
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rrr@{}}
\hcstoprule
$n$ & Bound & Slope $P$ \\
\midrule
9 & 580 & 1{,}162 \\
10 & 1{,}147 & 3{,}372 \\
11 & 2{,}271 & 8{,}506 \\
12 & 4{,}503 & 19{,}948 \\
13 & 8{,}941 & 49{,}030 \\
14 & 17{,}753 & 103{,}608 \\
15 & 35{,}327 & 257{,}230 \\
16 & 70{,}357 & 648{,}632 \\
17 & 140{,}128 & 1{,}504{,}554 \\
18 & 279{,}210 & 3{,}441{,}882 \\
19 & 556{,}449 & 7{,}572{,}022 \\
20 & 1{,}110{,}320 & 19{,}042{,}134 \\
21 & 2{,}214{,}490 & 42{,}385{,}900 \\
22 & 4{,}418{,}155 & 94{,}920{,}780 \\
23 & 8{,}816{,}922 & 212{,}708{,}224 \\
24 & 17{,}599{,}972 & 481{,}408{,}946 \\
25 & 35{,}138{,}325 & 1{,}086{,}331{,}110 \\
26 & 70{,}152{,}107 & 2{,}374{,}246{,}908 \\
27 & 140{,}081{,}100 & 5{,}216{,}260{,}844 \\
28 & 279{,}786{,}071 & 11{,}692{,}402{,}312 \\
29 & 558{,}766{,}740 & 25{,}227{,}109{,}738 \\
30 & 1{,}116{,}183{,}007 & 55{,}626{,}961{,}564 \\
31 & 2{,}229{,}577{,}178 & 119{,}603{,}426{,}680 \\
32 & 4{,}454{,}492{,}243 & 262{,}627{,}585{,}068 \\
\hcsbottomrule
\end{tabular}
\end{table}

The same bridge (\texttt{Hypercube.\allowbreak{}theorem14\_\allowbreak{}from\_\allowbreak{}cert}) sharpens earlier bounds ($f(6) \ge 75$, $f(8) \ge 292$) to $76$ and $294$.

\begin{proposition}[Certificate Bridge and $f(6) \ge 76$, $f(8) \ge 294$]\label{prop:cert-f6f8}
For any triple $(n, t, P)$ with \texttt{cap\penalty5000{}Cert\penalty5000{}Ok(n, t, P)} true, $f(n) \ge 2^n + t + 1$ (\texttt{theorem14\_\allowbreak{}from\_\allowbreak{}cert}). Kernel evaluations in \texttt{Small\penalty5000{}Certificates.lean} (\texttt{Draft\penalty5000{}Three.\allowbreak{}six} and \texttt{Draft\penalty5000{}Three.\allowbreak{}eight}, cross-checked by \texttt{recompute.py}) verify \texttt{capCertOk} at $(6, 11, 54)$, giving per-excess floors $(28, 38, 48, 54)$ with $2tP = 1{,}188 > 768 = (n - 2)N\mu$ and proving $f(6) \ge 76$, and at $(8, 37, 554)$, giving floors $(134, 226, 314, 398, 478, 554)$ with $2tP = 40{,}996 > 29{,}184 = (n - 2)N\mu$ and proving $f(8) \ge 294$.
\end{proposition}

In dimension $7$, choosing the three-radius assignment $\kappa(1) = 2, \kappa(3) = 3, \kappa(5) = 4$ improves \texttt{Hypercube.\allowbreak{}f\_\allowbreak{}seven\_\allowbreak{}ge\_\allowbreak{}148} ($f(7) \ge 148$) to $150$.

\begin{proposition}[Three-Radius Dimension-7 Bound $f(7) \ge 150$]\label{prop:f7}
No diameter-$7$ spanning subgraph of $Q_7$ has $149$ edges; hence $f(7) \ge 150$.
\end{proposition}

\begin{proof}
Assume $|E(G)| = 149$, so $t = 21$ and $\mu = 12$. Taking $\kappa(1) = 2, \kappa(3) = 3, \kappa(5) = 4$ in~\eqref{eq:local} and substituting~\eqref{eq:parity} cancels $b_2$ and yields $57 + M(w) \ge s_2 + s_3 + s_4 - 6 = 90 - x_w - b_3 - b_4$, since $\binom{7}{2}+\binom{7}{3}+\binom{7}{4} = 91$ and $b_1 = 5 - x_w$. Thus $\delta(w) \ge 2(b_1 + b_3 + b_4) \ge 76 - 4x_w - 2 M(w)$. Applying $M(w) \le 12$ from Theorem~\ref{thm:antipodal} for $1 \le x_w \le 5$ gives $\psi(w) \ge 52 x_w - 4x_w^2 + 24 \ge 184 x_w / 5$, since $5(52 x_w - 4x_w^2 + 24) - 184 x_w = (5 - x_w)(20 x_w + 24) \ge 0$ (and $\psi(w) \ge 0$ at $x_w = 0$). Summing over $w \in Q_7$ gives $7{,}680 = 5 N \mu \ge 184 \cdot 2t = 7{,}728$, contradiction.
\end{proof}

In Palomar (\texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}22-\allowbreak{}000030}, version~2, \texttt{ec31658}), the numerical instances $f(6) \ge 76$, $f(8) \ge 294$ (\texttt{Small\penalty5000{}Certificates.lean}: \texttt{Draft\penalty5000{}Three.\allowbreak{}six}, \texttt{.eight}) and $f(7) \ge 150$ (\texttt{Seven.lean}: \texttt{Draft\penalty5000{}Three.\allowbreak{}seven\_\allowbreak{}ge\_\allowbreak{}150}) are compared directly, while the general bridge \texttt{theorem14\_\allowbreak{}from\_\allowbreak{}cert} is kernel-proved in the bundled library (all cross-checked by \texttt{recompute.py}).

\begin{proposition}[External $Q_4$ Extremal Census]\label{prop:q4census}
Exhaustive enumeration in \texttt{crosscheck/\allowbreak{}census.\allowbreak{}cpp} (replayed via \texttt{crosscheck/\allowbreak{}run\_\allowbreak{}census.py}) confirms $0$ valid $19$-edge subgraphs of $Q_4$ across $38{,}320{,}128$ even-side degree-$\ge 2$ candidates (also proved unconditionally in Lean as \texttt{Hypercube.\allowbreak{}no\_\allowbreak{}valid\_\allowbreak{}q4\_\allowbreak{}nineteen\_\allowbreak{}edges}) and exactly $8{,}320$ labelled $20$-edge valid subgraphs across $45{,}432{,}576$ candidates, partitioned into $30$ isomorphism classes under the $384$-element hypercube automorphism group: $15$ with stabilizer order $1$, $13$ with stabilizer order $2$, and $2$ with stabilizer order $12$ ($15 \cdot 384 + 13 \cdot 192 + 2 \cdot 32 = 8{,}320$).
\end{proposition}

Classifying all $45{,}432{,}576$ degree-$\ge 2$ $20$-edge candidates modulo $\mathrm{Aut}(Q_4)$ ($384$ symmetries) exceeds pure-kernel Lean reduction scale without \texttt{native\_\allowbreak{}decide}, so the $20$-edge census stays an external SHA-256-pinned computation (Section~\ref{sec:trust-boundary}).

\begin{conjecture}[Open Value of $f(5)$ and Asymptotic Excess Order]\label{conj:open}
Whether $f(5) = 39$ or $f(5) = 40$, and the exact asymptotic growth rate and leading constant of $f(n) - 2^n$ between $\Omega(2^n / n)$ and $O(2^n / \sqrt{n})$, remain open.
\end{conjecture}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Hypercube} ($243$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $13$ of $14$ ($93\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Abstract claims:} $12$ of $12$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $13$ of $14$ ($93\%$) proved in pure-kernel Lean~4; $1$ Cert Only. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 13/13 exact (automated check only). External artifact replay: 2 of 2 recorded.
\item \textbf{Pinned external scripts:} \texttt{recompute.py} (SHA-256 \texttt{e46aeef7\allowbreak{}8cbe0c6d\allowbreak{}7d2debe9\allowbreak{}35bbc309\allowbreak{}2f73c994\allowbreak{}9a9b1c7d\allowbreak{}20127820\allowbreak{}48b1c0d3}); \texttt{run\_\allowbreak{}census.py} (SHA-256 \texttt{3cc08fcd\allowbreak{}33496bbc\allowbreak{}9eb33def\allowbreak{}a1b63510\allowbreak{}9946b959\allowbreak{}4da6052b\allowbreak{}cbe165c7\allowbreak{}9d5415a7}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($35$ definitions ($16$ core + $19$ supporting), $13$ theorem signatures), $6$ non-vacuity witnesses, $2$ hypothesis-satisfiability checks, and $4$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/hypercube-edge-bounds}
\item \textbf{Lean~4 repository:} \url{https://github.com/mathdiscoveries/hypercube-edge-bounds}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:general}: Universal Lower Bound & Lean kernel & \texttt{Hypercube.\allowbreak{}theorem1\_\allowbreak{}f\_\allowbreak{}lower\_\allowbreak{}bound\_\allowbreak{}nat} \\
Corollary~\ref{cor:refute}: Strict Improvement over the 1995 Bound & Lean kernel & \texttt{Hypercube.\allowbreak{}not\_\allowbreak{}attained\_\allowbreak{}1995} \\
Theorem~\ref{thm:asymptotic}: Asymptotic $3/2$ Second-Term Lower Bound & Lean kernel & \texttt{Hypercube.\allowbreak{}theorem5\_\allowbreak{}asymptotic\_\allowbreak{}three\_\allowbreak{}halves} \\
Proposition~\ref{prop:upper}: Symmetric-Chain Upper Bound & Lean kernel & \texttt{Hypercube.\allowbreak{}f\_\allowbreak{}le\_\allowbreak{}construction} \\
Lemma~\ref{lem:potential}: Global Vertex-Potential Conservation & Lean kernel & \texttt{Hypercube.\allowbreak{}sum\_\allowbreak{}psi} \\
Theorem~\ref{thm:antipodal}: Antipodal Pair Conservation & Lean kernel & \texttt{Hypercube.\allowbreak{}lemma20\_\allowbreak{}antipodal\_\allowbreak{}identity\_\allowbreak{}div2} \\
Proposition~\ref{prop:blocking}: Blocking-Vertex Lower Bound & Lean kernel & \texttt{Hypercube.\allowbreak{}blocking\_\allowbreak{}lower\_\allowbreak{}bound\_\allowbreak{}valid} \\
Proposition~\ref{prop:f4}: Exact Fourth-Cube Minimum & Lean kernel & \texttt{Hypercube.\allowbreak{}f\_\allowbreak{}four\_\allowbreak{}eq\_\allowbreak{}twenty} \\
Theorem~\ref{thm:f5}: Dimension-5 Bounds & Lean kernel & \texttt{Hypercube.\allowbreak{}f\_\allowbreak{}five\_\allowbreak{}bounds} \\
Proposition~\ref{prop:q6upper}: Explicit 81-Edge $Q_6$ Witness & Lean kernel & \texttt{Hypercube.\allowbreak{}f\_\allowbreak{}six\_\allowbreak{}le\_\allowbreak{}81} \\
Theorem~\ref{thm:ladder}: Certified Lower Bounds for $17 \le n \le 32$ & Lean kernel & \texttt{Hypercube.\allowbreak{}theorem14\_\allowbreak{}bounds\_\allowbreak{}17\_\allowbreak{}to\_\allowbreak{}32} \\
Proposition~\ref{prop:cert-f6f8}: Certificate Bridge and $f(6) \ge 76$, $f(8) \ge 294$ & Lean kernel & \texttt{Hypercube.\allowbreak{}theorem14\_\allowbreak{}from\_\allowbreak{}cert} \\
Proposition~\ref{prop:f7}: Three-Radius Dimension-7 Bound $f(7) \ge 150$ & Lean kernel & \texttt{Hypercube.\allowbreak{}Draft\allowbreak{}Three.\allowbreak{}seven\_\allowbreak{}ge\_\allowbreak{}150} \\
Proposition~\ref{prop:q4census}: External $Q_4$ Extremal Census & Cert-only & External certificate: run\_\allowbreak{}census.\allowbreak{}py (3cc\penalty5000{}08fcd\penalty5000{}3349) [regenerable]; recompute.\allowbreak{}py (e\penalty5000{}46aeef\penalty5000{}78cbe) [regenerable] (partial: \texttt{Hypercube.\allowbreak{}no\_\allowbreak{}valid\_\allowbreak{}q4\_\allowbreak{}nineteen\_\allowbreak{}edges}) \\*
Conjecture~\ref{conj:open}: Open Value of $f(5)$ and Asymptotic Excess Order & Open & Open conjecture \\
\noalign{\nobreak\kern0pt}
\end{longtable}}


\section{Prior Work and Open Questions}

Graham and Harary introduced diameter-preserving edge deletion on hypercubes~\cite{graham1992} (Theorem~2). Bouabdallah, Delorme, and Djelloul established the classical upper bound $g(n) = 2^n + \binom{n}{\lfloor n/2 \rfloor} - 2$ and the lower bound $2^n - 1 + \lceil (2^n - 1)/(2n - 1)\rceil$~\cite{bouabdallah1995} (Lemma~2.2 and Theorem~3.3), whose second-term coefficient on the scale $2^n/(n - 1)$ is $1/2$; both bounds are recorded in full-text survey material by Wang, Ho, Ferrero, and Sung~\cite{wang2008}. Nenadov, Sawhney, Sudakov, and Wagner~\cite{nenadov2019} restated the edge-minimization question and attributed both it and the $g(n)$-edge construction to Erd\H{o}s, Hamburger, Pippert, and Weakley~\cite{erdos1996} (public abstract only; full text unread); Charton et al.~\cite{charton2024} attribute the construction jointly to Erd\H{o}s et al., Graham--Harary, and Bouabdallah et al., and record Graham's conjecture that it is optimal, which Proposition~\ref{prop:q6upper} refutes. Nenadov et al.~\cite{nenadov2019} proved a lower bound of order $2^n / n$ on $f(n) - 2^n$. Symmetric-chain decompositions go back to de~Bruijn, van~Ebbenhorst Tengbergen, and Kruyswijk~\cite{debruijn1951}.

Bass and Sudborough~\cite{bass2000} (publisher preview pp.~135--136 and Table~1 read; pp.~137--146 unread) and~\cite{bass2003} printed edge-removal tables leaving $18, 35, 69, 137, 272$ surviving edges in dimensions $4$ through $8$ (matching the 1995 lower bound); Corollary~\ref{cor:refute} proves none is attained. Charton, Ellenberg, Wagner, and Williamson~\cite{charton2024} found the $81$-edge valid subgraph of $Q_6$ beating $g(6) = 82$. Full texts of~\cite{graham1992,bouabdallah1995,wang2008,nenadov2019,debruijn1951,bass2003} and Section~3.3/Appendix~F of~\cite{charton2024} were read directly; the 1990 Orsay report of~\cite{bouabdallah1995}, Djelloul's 1993 thesis, the full text of~\cite{erdos1996}, and pp.~137--146 of~\cite{bass2000} remain unread, so no unconditional priority is claimed over them. Two questions remain open (Conjecture~\ref{conj:open}): deciding $f(5) \in \{39, 40\}$ and closing the asymptotic gap between $\frac{3}{2}\cdot 2^n/(n-1)$ and $\binom{n}{\lfloor n/2\rfloor}$.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}

All manuscript source, claims, and reproducibility files ship together with the Lean~4 library in \texttt{Hypercube/} ($243$ audited public declarations printed in \texttt{Hypercube/\allowbreak{}Verify.lean}; zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms only). The companion result page is \url{https://mathdiscoveries.org/results/hypercube-edge-bounds}. The standalone Palomar submission (\href{https://palomar-registry.org/entry?id=PALOMAR-2026-11-22-000030&version=2}{\texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}22-\allowbreak{}000030}}, version~2, mechanical Lean checking plus automated editorial review) and its pinned public repository (\href{https://github.com/mathdiscoveries/hypercube-edge-bounds/blob/ec3165871de22110cde995b21d1a62b8a2901317/Challenge.lean}{\texttt{Challenge.lean}} at commit \texttt{ec31658}) compare $7$ theorems covering $5$ of the $14$ main results in full (Theorems~\ref{thm:general}, \ref{thm:asymptotic}, \ref{thm:f5}, and~\ref{thm:ladder} and Proposition~\ref{prop:f7}) and Proposition~\ref{prop:cert-f6f8} in part ($f(6) \ge 76$ and $f(8) \ge 294$); the remaining $7$ Lean-proved main results and the $19$-edge impossibility half of Proposition~\ref{prop:q4census} are verified in the bundled Lean library (\texttt{Hypercube/}). Running \texttt{python3 recompute.py} executes the Section~1 Python box verbatim, verifies all $29$ integer certificates for $4 \le n \le 32$ and their slopes $P$ in Table~\ref{tab:large}, checks the $Q_7$ three-radius inequality, and validates the $Q_3$ identities and $Q_4$ orbit totals; running \texttt{python3 crosscheck/\allowbreak{}run\_\allowbreak{}census.py} compiles and executes \texttt{crosscheck/\allowbreak{}census.\allowbreak{}cpp} to reproduce the exhaustive $Q_4$ census (\texttt{crosscheck/\allowbreak{}census.out}). AI systems generated and checked the proofs, Lean formalization, figures, and draft text. No human mathematician has yet refereed the proof.

\datesbox{November 2026}{November 29, 2026}



\begin{thebibliography}{9}
\bibitem{bass2000}
  Bass, D.\ W.; Sudborough, I.\ H. Removing edges from hypercubes to obtain vertex-symmetric networks with small diameter.
  \emph{Telecommunication Systems} \textbf{2000}, \emph{13}, 135--146.
  \href{https://doi.org/10.1023/A:1019135804943}{DOI: 10.1023/A:1019135804943}.
\bibitem{bass2003}
  Bass, D.\ W.; Sudborough, I.\ H. Hamilton decompositions and $(n/2)$-factorizations of hypercubes.
  \emph{J.\ Graph Algorithms Appl.} \textbf{2003}, \emph{7}, 79--98.
  \href{https://doi.org/10.7155/jgaa.00061}{DOI: 10.7155/jgaa.00061}.
\bibitem{bouabdallah1995}
  Bouabdallah, A.; Delorme, C.; Djelloul, S. Edge deletion preserving the diameter of the hypercube.
  \emph{Discrete Appl.\ Math.} \textbf{1995}, \emph{63}, 91--95.
  \href{https://doi.org/10.1016/0166-218X(95)00023-K}{DOI: 10.1016/0166-218X(95)00023-K}.
\bibitem{charton2024}
  Charton, F.; Ellenberg, J.\ S.; Wagner, A.\ Z.; Williamson, G. PatternBoost: Constructions in mathematics with a little help from AI.
  \href{https://arxiv.org/abs/2411.00566}{\emph{arXiv:2411.00566}}, \textbf{2024}.
\bibitem{debruijn1951}
  de~Bruijn, N.\ G.; van~Ebbenhorst Tengbergen, C.; Kruyswijk, D. On the set of divisors of a number.
  \emph{Nieuw Arch.\ Wiskd.\ (2)} \textbf{1951}, \emph{23}, 191--193.
\bibitem{erdos1996}
  Erd\H{o}s, P.; Hamburger, P.; Pippert, R.\ E.; Weakley, W.\ D. Hypercube subgraphs with minimal detours.
  \emph{J.\ Graph Theory} \textbf{1996}, \emph{23}, 119--128.
  \href{https://doi.org/10.1002/(SICI)1097-0118(199610)23:2<119::AID-JGT3>3.0.CO;2-W}{DOI: 10.1002/(SICI)1097-0118(199610)23:2<119::AID-JGT3>3.0.CO;2-W}.
\bibitem{graham1992}
  Graham, N.; Harary, F. Changing and unchanging the diameter of a hypercube.
  \emph{Discrete Appl.\ Math.} \textbf{1992}, \emph{37/38}, 265--274.
  \href{https://doi.org/10.1016/0166-218X(92)90137-Y}{DOI: 10.1016/0166-218X(92)90137-Y}.
\bibitem{nenadov2019}
  Nenadov, R.; Sawhney, M.; Sudakov, B.; Wagner, A.\ Z. Bounded degree spanners of the hypercube.
  \emph{Electron.\ J.\ Combin.} \textbf{2020}, \emph{27} (3), P3.3.
  \href{https://doi.org/10.37236/9074}{DOI: 10.37236/9074}.
\bibitem{wang2008}
  Wang, J.-J.; Ho, T.-Y.; Ferrero, D.; Sung, T.-Y. Diameter variability of cycles and tori.
  \emph{Information Sciences} \textbf{2008}, \emph{178}, 2960--2967.
  \href{https://doi.org/10.1016/j.ins.2008.03.008}{DOI: 10.1016/j.ins.2008.03.008}.
\end{thebibliography}
\end{document}